\documentclass[12pt]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\usepackage{amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{needspace}
\usepackage[
  backend=biber,
  style=alphabetic,
  sorting=nyt,
  maxnames=99,
  giveninits=true,
  doi=true,
  url=false,
  isbn=false,
  eprint=true
]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={The independence of strongly Cantorian union in New Foundations},
  pdfauthor={Zhenyu Sun}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\NF}{\mathsf{NF}}
\newcommand{\NFU}{\mathsf{NFU}}
\newcommand{\ZFC}{\mathsf{ZFC}}
\newcommand{\Ax}{\mathsf{AxCount}}
\newcommand{\SCU}{\mathsf{SCU}}
\newcommand{\Bad}{\mathsf{B}_{2}}
\newcommand{\SC}{\operatorname{SC}}
\newcommand{\Con}{\operatorname{Con}}
\newcommand{\Fin}{\operatorname{Fin}}
\newcommand{\Fix}{\operatorname{Fix}}
\newcommand{\T}{\mathsf T}
\newcommand{\TP}{\mathsf T_{\!c}}
\newcommand{\Pow}{\mathcal P}
\newcommand{\Ps}{\mathcal P_{\mathrm s}}
\newcommand{\two}{\mathbf{2}}
\newcommand{\pr}[2]{\langle #1,#2\rangle}
\newcommand{\KP}{\operatorname{kp}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\onto}{\twoheadrightarrow}
\newcommand{\sm}{\mathbin{\smallsetminus}}
\newcommand{\ieq}{\ \equiv_{\mathrm{con}}\ }
\newcommand{\id}{\mathrm{id}}
\newcommand{\Ar}{\mathcal A}
\newcommand{\supp}{\operatorname{Supp}}
\newcommand{\card}{\operatorname{Card}}
\newcommand{\cf}{\operatorname{cf}}

\title{The independence of strongly Cantorian union\\in New Foundations}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle

\begin{abstract}
A set is strongly Cantorian if its singleton map has a set graph.
The union principle asserts that the union of a strongly Cantorian
family of strongly Cantorian sets is strongly Cantorian. We prove
its independence from Quine's New Foundations ($\NF$). From any model of $\NF$ with the Axiom of
Counting we construct another such model with a countably infinite
family of disjoint pairs. For the union $Y$ of these pairs there is
neither an injection nor a surjection in either direction between
$Y$ and $\{\{y\}:y\in Y\}$.
An equivariant coding of supported subsets allows a permutation to
interchange two points while fixing every singleton in the target.

The construction preserves arithmetic and each fixed finite iterate of
the power set of the natural numbers. Failure of the union principle
implies Counting and is equiconsistent with it over $\NF$.
\end{abstract}

\tableofcontents
\newpage

\section{Introduction}\label{sec:intro}

Let $X$ be a family of disjoint pairs. On each $A\in X$ the graph
$S_A$ of $x\mapsto\{x\}$ consists of two ordered pairs. To obtain
the singleton graph on the union, one would like to write
\[
                  S_{\bigcup X}=\bigcup_{A\in X} S_A .
\]
In Quine's New Foundations \cite{Quine} the difficulty lies in forming
the family on the right. Even a given enumeration of the pairs need
not give an enumeration of their singleton graphs.

For any set $A$ write $\T A=\{\{x\}:x\in A\}$. This set always exists
in $\NF$. We call $A$ \emph{Cantorian} if there is a bijection
$A\to\T A$ and \emph{strongly Cantorian}, written $\SC(A)$, if the
particular bijection $x\mapsto\{x\}$ has a set graph. Throughout, a
map in a model is required to have a graph in that model. The principle
of \emph{strongly Cantorian union} is the universal closure of
\begin{equation*}\tag{SCU}\label{eq:scu}
 \SC(X)\ \land\ (\forall A\in X)\,\SC(A)
       \quad\Longrightarrow\quad \SC\!\left(\bigcup X\right).
\end{equation*}
Forster \cite[Remark~2]{Forster} and Forster, Lewicki and Vidrine
\cite[\S5.2, Result~1]{FLV} observed that the conclusion is precisely
what permits us to collect the individual graphs. Given $S_{\bigcup X}$,
one recovers $S_A$ by restriction. With the type-preserving pairs of
Section~\ref{sec:adjust}, $A$ and the restricted graph have the same
type, so this operation has a set graph on $X$. In the other direction,
taking the union suffices.

The same issue arises in composing maps. Call a map \emph{small} if
each fibre is strongly Cantorian. A fibre of a composite is a union
of fibres of the first map indexed by a fibre of the second.
Forster \cite[p.~1]{Forster} identified $\SCU$ with closure under
composition, one of the axioms for small maps
\cite[Theorem~29]{FLV}. Choice gives $\SCU$ in $\NFU$, the theory with
urelements \cite[Theorem~32]{FLV}. Specker's theorem \cite{Specker}
excludes Choice in pure $\NF$.

Let $\omega$ denote the set of Frege natural numbers. Rosser's Axiom of
Counting, denoted by $\Ax$, is equivalent to $\SC(\omega)$. Countability
will always be internal. In particular, a countably infinite family
admits a set bijection with the $\omega$ of the model in question.
Write $\Bad$ for the assertion that there is a countably infinite
strongly Cantorian family of pairwise disjoint two-element sets whose
union $Y$ admits none of the four comparisons
\begin{equation}\label{eq:bad}
   Y\into\T Y,\qquad \T Y\into Y,\qquad
   Y\onto\T Y,\qquad \T Y\onto Y .
\end{equation}

\begin{theorem}\label{thm:main}
For every $M\models\NF+\Ax$ there is an $N\models\NF+\Ax+\Bad$.
There is an external isomorphism of their natural number structures,
with order, addition and multiplication. It extends through all fixed
finite iterates of the two models' power sets, preserving membership
between consecutive levels.
\end{theorem}

In particular, standard natural numbers stay standard. More generally,
any sentence in the language of arithmetic with these additional sorts
and their consecutive membership relations that fails in $M$ still fails
in $N$ (Corollary~\ref{cor:conservative}).

\begin{theorem}\label{thm:strength}
The theory $\NF$ proves $\neg\SCU\Rightarrow\Ax$. Writing $\equiv_{\mathrm{con}}$
for first-order equiconsistency, we have
\begin{align*}
    \NF+\SCU &\ieq \NF,\\
    \NF+\neg\SCU &\ieq \NF+\Ax \ieq \NF+\Ax+\Bad .
\end{align*}
In $\ZFC$ there are models of both $\NF+\SCU$ and $\NF+\neg\SCU$.
\end{theorem}

If Counting fails, every strongly Cantorian set is internally
finite. Even then one must justify collecting a possibly nonstandard
finite family of graphs. Section~\ref{sec:finite} does this by fitting
all members of the family into one of maximum size. Orey's theorem
gives the consistency of failure of Counting relative to $\NF$.
For the other direction the construction of Holmes and Wilshaw
supplies a starting model with Counting. Only
Section~\ref{sec:conclusions} and Appendix~\ref{app:omega} use these
external results.

The idea of the counterexample is visible in two rows of pairs. Allow
the two points at each position of each row to be interchanged
independently. Require every graph to respect all flips beyond some
position. A flip that interchanges both the points and their
singletons respects the singleton graph on that pair.
We shall make the singletons respond to the flips of the \emph{other}
row. A flip far enough along the first row then interchanges two
arguments while fixing every possible value in its row of singletons.
Any map from the row to its singleton image must identify these
arguments. The unordered pairs themselves remain fixed.

To implement this idea, every point, including each point moved by a
flip, must have a distinct extension. Write $E(y)$ for the extension
of $y$. A permutation of the rows induces an automorphism $\tau$ of
the group of flips. We require
\[
                         E(gy)=\tau(g)E(y).
\]
Section~\ref{sec:twist} derives comprehension and a test for graphs
from this equation. Section~\ref{sec:coding} constructs $E$.
Section~\ref{sec:fixed} recovers the arithmetic of $M$ on fixed
points. The moving points give the pairs in Section~\ref{sec:pairs}.
On unions of rows the same equation determines the action of singleton
formation on cardinals (Section~\ref{sec:cardinals}).

\section{Singleton graphs and Counting}\label{sec:finite}

The axioms of $\NF$ are extensionality and comprehension for stratified
formulas in the language of membership and equality. A stratification
assigns integers to variables. Equality requires equal types and $x\in y$
requires the type of $y$ to exceed that of $x$ by one. Bound variables
are renamed apart. When a fixed parameter is needed at several types,
one may apply comprehension with separate parameter variables and then
give them all the same value. This convention does not permit splitting
a bound variable or the variable being collected.

\subsection{Changing the type of a variable}\label{sec:adjust}

We use ordered pairs $\pr{x}{y}$ of the same type as both coordinates.
Here is a construction within pure $\NF$. Start with Kuratowski pairs
to define equipollence, the Frege cardinal $|A|$ of a set $A$ (the set
of all sets equipollent with it), and cardinal successor. The natural
numbers form the least inductive set of cardinals. By the infinity
theorem of $\NF$ \cite{Specker}, successor on $\omega$ is injective
and misses zero. Extend it by the identity off $\omega$ to obtain an
injection $t:V\to V$ missing $0$, where $V$ is the universal set.
Its input and output can be given the same type. With square brackets
denoting direct image, put
\[
 d_0(v)=t[v],\qquad d_1(v)=t[v]\cup\{0\},\qquad
 \pr{x}{y}=d_0[x]\cup d_1[y].
\]
Each direct image preserves the type of the set to which it is applied.
The two injections $d_0,d_1$ have disjoint ranges, distinguished by
membership of $0$. Separating the two parts of the union recovers the
elements of $x$ and of $y$, and hence $x$ and $y$ by extensionality.

The existence of a graph is independent of these two pairing conventions.
For example, from a graph $R$ in homogeneous pairs one collects
$\{\{x\},\{x,y\}\}$ for $\pr{x}{y}\in R$. The point collected lies
two types above $x,y$. The reverse comprehension collects
$\pr{x}{y}$ two types below the Kuratowski code. Neither conversion
requires a homogeneous map between individual codes.

\begin{lemma}\label{lem:adjust}
A variable ranging over a fixed strongly Cantorian set can be used
at any prescribed finite list of types. Strong Cantorianity passes to
subsets, images under set maps, binary products, binary unions and
power sets. Moreover $\SC(\T A)$ is equivalent to $\SC(A)$.
\end{lemma}
\begin{proof}
Suppose $S_A$ exists. For $u$ of type $i$ and $v$ of type $i+1$,
the formula
\begin{equation}\label{eq:link}
                        \pr{v}{\{u\}}\in S_A
\end{equation}
says exactly that $v=u\in A$. Chain these links, quantifying over
the extra copies and using a separate parameter for $S_A$ at each
step. The chain is finite in the metatheory, as it depends only on
the formula. This argument uses a fixed graph $S_A$. It gives no
uniform choice of such graphs as $A$ varies in a family.

Restriction gives the subset assertion. For a set map $f:A\to B$,
the map $\T f:\T A\to\T B$ taking $\{x\}$ to $\{f(x)\}$ has a set
graph by stratification. If $f$ is onto, the relational composite
$(\T f)\circ S_A\circ f^{-1}$ is $S_B$, where $f^{-1}$ denotes the
converse relation. For products, follow $S_A\times S_B$ by the
homogeneous map $\pr{\{x\}}{\{y\}}\mapsto\{\pr{x}{y}\}$. For a
binary union take the union of the two graphs.

For $B\subseteq A$, direct image under the parameter $S_A$ sends
$B$ to $\T B$ by a homogeneous graph. The map $\T B\mapsto\{B\}$
also has a homogeneous graph, since its two entries have the same
type in terms of $B$. Their composite is $S_{\Pow(A)}$. Finally,
$\T A$ is an image of $A$ when $S_A$ exists. In the other direction,
the condition $\pr{\{x\}}{\{y\}}\in S_{\T A}$ collects exactly the
edges $\pr{x}{y}$ of $S_A$.
\end{proof}

The operation $\TP(|A|)=|\T A|$ on cardinals is well defined because
bijections lift to bijections. Counting asserts that $\TP(n)=n$ for
every $n\in\omega$. The type of a cardinal is one above that of a
representative, so
\begin{equation}\label{eq:count}
            C=\{\pr{\{|A|\}}{|\T A|}: |A|\in\omega\}
\end{equation}
is a set. Under Counting, $C^{-1}=S_\omega$. Conversely, if $S_\omega$
exists, form the set
\[
         F=\{n\in\omega:\pr{n}{n}\in C\circ S_\omega\}.
\]
It contains zero. If $n\in F$ and $|A|=n$, then $|\T A|=n$.
Adjoining a fresh point to $A$ adjoins a fresh singleton to $\T A$,
so $n+1\in F$. Thus $F=\omega$, proving $\Ax\leftrightarrow\SC(\omega)$.

\subsection{The incidence relation of a family}\label{sec:incidence}

For a family $X$ form the set
\begin{equation}\label{eq:inc}
             R_X=\{\pr{A}{\{u\}}: A\in X,\ u\in A\}.
\end{equation}
The singleton on the second coordinate makes the two entries
homogeneous. The first projection has fibre over $A$ isomorphic to
$\T A$. The image of the second projection is $\T(\bigcup X)$.
If $\SC(X)$, Lemma~\ref{lem:adjust} therefore gives
\begin{equation}\label{eq:incSC}
                   \SC(R_X)\ \Longleftrightarrow\ \SC(\bigcup X).
\end{equation}
For the reverse implication use $R_X\subseteq X\times\T(\bigcup X)$.

This proves one direction of Forster's observation on small maps.
If small maps compose and the hypotheses of \eqref{eq:scu} hold,
both $R_X\to X$ and $X\to\{\ast\}$ are small.
Their composite gives $\SC(R_X)$. Conversely, assume $\SCU$ and take
small maps $A\xrightarrow{f} B\xrightarrow{g} C$. For $c\in C$ put
$B_c=g^{-1}[\{c\}]$. The fibre of $gf$ over $c$ is the union of
the image of
\[
       \T B_c\longrightarrow\Pow(A),\qquad
                      \{b\}\longmapsto f^{-1}[\{b\}] .
\]
This map has a homogeneous graph, and its domain is strongly Cantorian.
Its image thus satisfies the hypotheses of \eqref{eq:scu}. The composite
is small.

\begin{lemma}\label{lem:inf}
In $\NF$, an infinite strongly Cantorian set implies $\Ax$.
\end{lemma}
\begin{proof}
Let $A$ be such a set. The finite subsets $\Fin(A)$ form a strongly
Cantorian subset of $\Pow(A)$. Here and below $B$ is finite if
$|B|\in\omega$ in the model. The natural numbers represented by subsets
of $A$ form a set by stratification. It contains zero and is closed
under successor, since any finite $B\subseteq A$ omits a point of $A$.
Thus every natural number is represented. The map $B\mapsto|B|$ on
$\Fin(A)$ has a set graph by \eqref{eq:link}, applied to $B$ to
compensate for the type rise in $|B|$. Its image $\omega$ is strongly
Cantorian.
\end{proof}

\begin{proposition}\label{prop:finite}
If $X$ is a finite strongly Cantorian family of finite strongly
Cantorian sets, then $\SC(\bigcup X)$. Consequently
$\NF\vdash\neg\Ax\Rightarrow\SCU$.
\end{proposition}
\begin{proof}
We may assume $X\ne\varnothing$. We will embed $R_X$ in
$X\times\T A_*$ for a single $A_*\in X$. This avoids induction on
the unstratified assertion of strong Cantorianity.

For a stratified property of subfamilies $Z\subseteq X$ we can use
finite adjunction induction. Indeed the $n\in\omega$ for which every
such $Z$ of size $n$ has the property form a set. If $|Z|=n+1$ and
$A\in Z$, take a bijection from $Z$ to an $n$-element set with one
new point adjoined. A transposition in the target sends the image
of $A$ to the new point if necessary. Restriction now gives
$|Z\sm\{A\}|=n$. Thus the empty case and the adjunction step suffice
even for nonstandard finite families.

First apply this induction to the assertion that $Z$ is empty or has
a member of maximum size. At each adjunction compare the new member
with a previous maximum, if there is one. Comparison by injection
gives the two sets the same type, and finite cardinals are linearly
ordered. Take a member $A_*$ of maximum size in $X$.

Next consider the relation $H(A,f)$ saying that $A\in X$ and
$f:A\into A_*$. It is homogeneous in $A,f$, since the graph $f$
has the same type as its domain. The subfamilies $Z$ on which $H$
has a functional subrelation with domain $Z$ form a set. The empty
function starts the induction, and a single injection for a new
member extends any such function. We obtain a set assignment
$A\mapsto f_A$ on $X$. Now use
\[
   R_X\longrightarrow X\times\T A_*,
   \qquad \pr{A}{\{u\}}\longmapsto\pr{A}{\{f_A(u)\}} .
\]
Both coordinates on each side have the type of $A$, one above $u$.
This embeds $R_X$ in a strongly Cantorian set. Apply
\eqref{eq:incSC}. If Counting fails, Lemma~\ref{lem:inf} makes every
strongly Cantorian set finite, so the result applies to every $X$
in \eqref{eq:scu}.
\end{proof}

Finiteness alone would not justify the argument. If every internally
finite set had a singleton graph, each finite cardinal would be fixed
by $\TP$, which is Counting itself.

\section{A change of action between types}\label{sec:twist}

We first specify the properties of the extension map that will be
needed. This separates the proof of comprehension from the construction
of the map. Fix $M\models\NF+\Ax$. An \emph{$M$-set} is a set in $M$,
and all the group and action data in this section are given by sets
and set maps in $M$. We identify an $M$-set with its collection of
members when describing it externally.

Let a group $G$ act on a set $D$, and let
$K_0\supseteq K_1\supseteq\cdots$ be subgroups indexed by $\omega^M$,
with the relation $g\in K_n$ given by a set of pairs $\pr{n}{g}$.
A point has \emph{support} $n$ if every $g\in K_n$ fixes it.
We assume every point of $D$ has a support. On subsets we use the
direct image action $gB=\{gx:x\in B\}$. Thus
\begin{equation}\label{eq:supported}
  \supp(B)=\{n\in\omega^M:(\forall g\in K_n)\ gB=B\},\qquad
  \Ps(D)=\{B\subseteq D:\supp(B)\ne\varnothing\}.
\end{equation}
These are internal definitions. In testing support one can give
$n,g,x,gx$ a common type, one below $B$, and test
$x\in B\leftrightarrow gx\in B$ for every $x\in D$.
The condition on $B$ is setwise invariance. Its elements need not
have a common support.

Let $\tau$ be an automorphism of $G$ with $\tau[K_n]=K_n$ for each $n$.
Suppose we have a bijection in $M$
\begin{equation}\label{eq:twist}
 E:D\longrightarrow\Ps(D),\qquad E(gy)=\tau(g)E(y).
\end{equation}
On the points of $D$ define a structure $N$ by
\begin{equation}\label{eq:E}
                   x\in_N y\quad\Longleftrightarrow\quad
                   M\models x\in E(y).
\end{equation}
We call $E(y)$ the extension of $y$. The same object $y$ is a point
of $D$ in $M$ and a set in $N$. Its members in $N$ are read from $E(y)$.

\subsection{Comprehension with parameters}

\begin{theorem}\label{thm:comp}
Under these hypotheses $N$ is a model of pure $\NF$.
\end{theorem}
\begin{proof}
Two points with the same members in $N$ have equal extensions by
extensionality in $M$. Injectivity of $E$ gives equality of the points.

Fix a stratified formula $\varphi(x,\bar a)$ in the pure language,
and translate its levels so that $x$ has level zero. We need the
collection
\begin{equation}\label{eq:compset}
           B=\{d\in D:N\models\varphi(d,\bar a)\}
\end{equation}
to be both a set in $M$ and supported. The first condition uses the
graph of $E$. The second uses its transformation law.

For the first condition, restrict each variable at level $i$ to $D$,
using a parameter $D^{[i]}$ of type $i+1$. In place of $u\in v$ with
$u$ at level $i$ write
\begin{equation}\label{eq:atomic}
        \exists z\,\bigl(\pr{v}{z}\in E^{[i+1]}\land u\in z\bigr).
\end{equation}
Both $v$ and $z$ have type $i+1$ and the graph parameter has type
$i+2$. Equality is unchanged. The translated formula is stratified,
including the restriction on $x$. Interpret all copies of the domain
by $D$ and all copies of the graph by $E$. Induction on this fixed
formula identifies the set obtained by comprehension in $M$ with
\eqref{eq:compset}.

For support, return to the original formula. Fix $g\in G$ and act on
a value at level $i$ by $\gamma_i=\tau^{-i}(g)$. This choice is
forced by the relation $\tau(\gamma_{i+1})=\gamma_i$ and the
requirement $\gamma_0=g$. For a membership atom we obtain
\begin{equation}\label{eq:invariance}
 \gamma_i u\in E(\gamma_{i+1}v)
 \quad\Longleftrightarrow\quad
 \gamma_i u\in\gamma_i E(v)
 \quad\Longleftrightarrow\quad u\in E(v).
\end{equation}
Here membership is in $M$. Equality compares values at the same
level. Each $\gamma_i$ permutes the entire range of a quantifier at
level $i$. Induction now proves invariance of truth under the
indicated changes of all free values.

Take $n$ to be the maximum of supports for the finitely many parameters,
or zero if there are none. For $g\in K_n$ all the $\gamma_i$ belong to
$K_n$, even at negative levels. Hence the parameters stay fixed and
$d$ moves to $gd$. This proves $gB=B$ for every element of $K_n$ in
$M$, so $n\in\supp(B)$. The point $E^{-1}(B)$ witnesses comprehension in $N$.
\end{proof}

In particular, the proof never requires the graph of $E$ to be
invariant under the diagonal action. The parameter copies in
\eqref{eq:atomic} serve only to form an $M$-set.

\subsection{Graphs and the singleton map}

For $x,y\in D$ write
\[
 \sigma(x)=E^{-1}(\{x\}),\qquad
 u(x,y)=E^{-1}(\{x,y\}),\qquad
 \KP(x,y)=u(\sigma(x),u(x,y)).
\]
A common support for $x$ and $y$ supports both $\{x\}$ and $\{x,y\}$. These expressions give
the singleton, unordered pair and Kuratowski pair in $N$. In a
formula of $M$, the first two expressions raise type by one and
the last by two. Applying \eqref{eq:twist} to their extensions gives
\begin{align}
  g\sigma(x)&=\sigma(\tau(g)x),&
  gu(x,y)&=u(\tau(g)x,\tau(g)y),\label{eq:sigma}\\
  g\KP(x,y)&=\KP(\tau^2(g)x,\tau^2(g)y).\label{eq:pair}
\end{align}
The extra power of $\tau$ in the last formula disappears from the
criterion for a graph, since $\tau^2$ permutes each $K_n$.

\begin{lemma}[Transfer of graphs]\label{lem:transfer}
A binary relation on the points of $D$ is represented by a set of
ordered pairs in $N$ if and only if its homogeneous graph $R$ is
an $M$-set and, for some $n\in\omega^M$,
\begin{equation}\label{eq:graph}
       \pr{x}{y}\in R\quad\Longleftrightarrow\quad
       \pr{gx}{gy}\in R
       \qquad(x,y\in D,\ g\in K_n).
\end{equation}
For a function this means that $K_n$ preserves the domain and
$f(gx)=gf(x)$ there.
\end{lemma}
\begin{proof}
For an $M$-graph $R$ form
$R^\sharp=\{\KP(x,y):\pr{x}{y}\in R\}$ in $M$. The output has type
two above the coordinates. The graph of $E^{-1}$ is used with
separate parameter copies at the two levels. Conversely, from the
extension $B$ of a Kuratowski-coded graph in $N$ collect the
homogeneous pairs with $\KP(x,y)\in B$. Both comprehensions are
stratified and are inverse on these graphs. By \eqref{eq:pair},
$K_n$ fixes $R^\sharp$ setwise precisely when \eqref{eq:graph} holds.
Thus $E^{-1}(R^\sharp)$ exists exactly in the required case. The
pair conversion of Section~\ref{sec:adjust} applies also in $N$.
\end{proof}

\begin{proposition}[Singleton criterion]\label{prop:criterion}
Let $a\in N$ and $A=E(a)$. Then $N\models\SC(a)$ if and only if
$M\models\SC(A)$ and
\begin{equation}\label{eq:criterion}
        \exists n\in\omega^M\ \forall g\in K_n\ \forall x\in A
                          \quad gx=\tau(g)x .
\end{equation}
\end{proposition}
\begin{proof}
The function $x\mapsto\sigma(x)$ on $A$ has an $M$-set graph exactly
when $x\mapsto\{x\}$ does, by composition with $E$ or $E^{-1}$.
Increase the proposed support to support $A$ as well. By
Lemma~\ref{lem:transfer} the remaining condition is
$\sigma(gx)=g\sigma(x)$. Apply \eqref{eq:sigma} and cancel $\sigma$.
\end{proof}

For a set of fixed points the second condition is automatic. The
construction below will give both a large supply of fixed points and
pairs of points on which the two actions disagree arbitrarily far out.

\section{Coding supported subsets}\label{sec:coding}

We now work entirely in $M$. In particular, $\omega$ means $\omega^M$,
and all subsets and maps in the construction belong to $M$.
Fix a nonempty strongly Cantorian set $I$ and a permutation $\pi$ of
$I$. Two rows interchanged by $\pi$ will suffice for \eqref{eq:bad}.
Allowing arbitrary $I$ will show how much of the permutation can be
recovered from the cardinals of unions of rows.

\subsection{Flips and prefixes}

Put $\two=\{0,1\}$ with addition modulo two, and set
\[
 G=\Pow(\omega\times I),\qquad
                (\tau g)(m,k)=g(m,\pi k).
\]
Here $g(m,k)$ is the indicator of $\pr{m}{k}\in g$, and addition
in $G$ is symmetric difference. The coordinate $(m,k)$ refers to position $m$
in row $k$. Write $g|n$ for the element equal to $g$ at $m<n$ in
every row and zero elsewhere. Put
\[
                 K_n=\{g:g|n=0_G\},\qquad
                 G_n=\{s:s|n=s\}.
\]
Then $\tau$ preserves both subgroups and $g-(g|n)\in K_n$. Since
$G$ is abelian, a subset $B$ of a $G$-set and any translate $gB$
have exactly the same supports.

By Counting and Lemma~\ref{lem:adjust}, $\omega$, $I$ and
$G=\Pow(\omega\times I)$ are strongly Cantorian. In particular, for
any set action on $Z$, the induced action on $\Pow(Z)$ has a set
graph. For the edge $(g,B,gB)$ give the entries type one. To compute
the images of the elements of $B$ use a copy of $g$ at type zero
linked by $S_G$ as in \eqref{eq:link}. This argument puts no
restriction on $Z$.

We need two kinds of points. A point of the first kind will record
an entire prefix, and one of the second kind will record a single bit.
Let $Q$ be the disjoint union, coded by tagged homogeneous tuples, of
\[
  q_{n,s}\quad(n\in\omega,\ s\in G_n),\qquad
  r_{m,k,b}\quad(m\in\omega,\ k\in I,\ b\in\two).
\]
Define the action and a permutation $h_Q$ of $Q$ by
\begin{align}
 gq_{n,s}&=q_{n,s+(g|n)},&
 gr_{m,k,b}&=r_{m,k,b+g(m,k)},\label{eq:action}\\
 h_Q q_{n,s}&=q_{n,\tau s},&
 h_Q r_{m,k,b}&=r_{m,\pi^{-1}k,b}.\label{eq:hq}
\end{align}
The inverse on the row label gives
$(\tau g)(m,\pi^{-1}k)=g(m,k)$, so $h_Q(gq)=\tau(g)h_Q(q)$.
The two kinds of points have supports $n$ and $m+1$, respectively.

All these operations have homogeneous graphs. For example, to form
$g|n$ at the type of $g$ one tests $\pr{m}{k}\in g$ one level below
$g$ and compares $m$ with a copy of $n$ at that level. The same
links for $m,k$ allow evaluation of $g(m,k)$ in \eqref{eq:action}.
The tag set $Q$ is strongly Cantorian, being a subset of a tagged
union of products of strongly Cantorian sets.

Give the universal set $V$ the trivial action and put
\begin{equation}\label{eq:domain}
       Z=V\times Q,\qquad D=\Ps(Z),\qquad
       h(d)=(\id_V\times h_Q)[d].
\end{equation}
The action on $D$ is by direct image from $Z$. Thus $g$ moves only
the tag of $\pr{v}{q}$, even if $v$ itself belongs to $D$.
Every point of $D$ has a support by definition. Since $\tau[K_n]=K_n$,
$h$ and its inverse preserve $D$, and $h(gd)=\tau(g)h(d)$.

\subsection{An equivariant bijection}

\begin{theorem}\label{thm:equiv}
There is an equivariant set bijection $e:D\to\Ps(D)$.
Consequently $E=e\circ h$ satisfies \eqref{eq:twist}.
\end{theorem}
\begin{proof}
For the injection from $D$ to $\Ps(D)$ it suffices to embed $Z$
equivariantly in $D$ and then take direct images. In the other
direction the difficulty is that the first coordinate of $Z$ is
fixed. To place a moving subset of $D$ in $D$ we shall record its
translates in separate sections indexed by the prefix tags.

\paragraph{An embedding of the tagged points.}
Use $t:V\to V$ and $c=0\notin t[V]$ from Section~\ref{sec:adjust}.
For $\pr{v}{q}\in Z$ define
\begin{equation}\label{eq:m}
  \mu(v,q)=\{\pr{c}{q}\}\cup\{\pr{t(u)}{q}:u\in v\}.
\end{equation}
The first point recovers $q$ even for $v=\varnothing$. The others
recover every element of $v$, hence $v$ itself by purity and
extensionality. A support for $q$ supports $\mu(v,q)$, and moving
the tag commutes with $\mu$.

To see that $\mu$ has a set graph, give $v,q,w=\mu(v,q)$ type one.
Use a copy $q_0$ of type zero with $\pr{q}{\{q_0\}}\in S_Q$. The
test for membership of $z$ in $w$ becomes
\[
            z=\pr{c}{q_0}\quad\lor\quad
            \exists u\in v\ (z=\pr{t(u)}{q_0}),
\]
with $z,c,u,t(u),q_0$ all of type zero. This proves the required
homogeneity. Direct image now gives an equivariant injection
$i:D\to\Ps(D)$, $i(d)=\mu[d]$, since a support for $d$ also supports
its image.

\paragraph{Recording the translates.}
Let $B\in\Ps(D)$. For every $n\in\supp(B)$, the translate $gB$ is
determined by $g|n$. Store the elements of each such translate over
its prefix tag by putting
\begin{equation}\label{eq:j}
 j(B)=\{\pr{d}{q_{n,s}}: n\in\supp(B),\ s\in G_n,\ d\in D,\ sd\in B\}.
\end{equation}
The section at $q_{n,s}$ is $(-s)B$. Recording its elements keeps
$j(B)$ at the type of $B$. Recording the section itself as a first
coordinate would raise the type by one.

More explicitly, take the homogeneous relations $g\in K_n$,
$(s\in G_n\land q=q_{n,s})$ and $z=gd$ on their indicated domains
as set parameters. With $B$ at type one, the support test is
\begin{equation}\label{eq:Fix}
    (\forall g\in K_n)(\forall d\in D)\ (d\in B\leftrightarrow gd\in B),
\end{equation}
where $n,g,d,gd$ have type zero. The remaining tests in \eqref{eq:j}
use $s,q_{n,s},d,sd$ at that same type. Hence $B\mapsto j(B)$ has
a homogeneous set graph into $\Pow(Z)$. It is injective because
$\supp(B)$ is nonempty and
\[
        d\in B\quad\Longleftrightarrow\quad
        (\exists n\in\omega)\ \pr{d}{q_{n,0_G}}\in j(B).
\]
This also decodes the empty set.

For $W\subseteq Z$ write $W_{n,s}=\{d:\pr{d}{q_{n,s}}\in W\}$.
The support indices of $gB$ are those of $B$. For each such $n$,
the action on $Z$ leaves the first coordinate alone, so
\[
 \begin{aligned}
    (g j(B))_{n,s}
       &=j(B)_{n,s-(g|n)}=\bigl(-s+(g|n)\bigr)B\\
       &=(-s+g)B=j(gB)_{n,s}.
 \end{aligned}
\]
The second line uses $g-(g|n)\in K_n$. All other sections, including
those at the $r$-tags, are empty on both sides. Thus $j$ is equivariant.
Every support of $B$ supports $j(B)$, so $j$ takes values in $D$.

\paragraph{An invariant decomposition.}
Write $P=\Ps(D)$ and $D_0=D\sm j[P]$. Form
\[
       R=\bigcap\{C\subseteq D:D_0\subseteq C,\ (ji)[C]\subseteq C\}.
\]
This definition is stratified with the maps as parameters. The family
contains $D$ and is permuted by every $g\in G$, so $gR=R$.
Minimality gives $R=D_0\cup(ji)[R]$, since the right side is itself
closed under $ji$ and contained in $R$. Hence $j$ maps $P\sm i[R]$
bijectively onto $D\sm R$. The map $e$ equal to $i$ on $R$ and
$j^{-1}$ on $D\sm R$ is the desired equivariant set bijection.
Finally $e(h(gy))=e(\tau(g)h(y))=\tau(g)e(h(y))$.
\end{proof}

We henceforth use this $E$ in \eqref{eq:E}. Theorem~\ref{thm:comp}
gives a model $N$ of $\NF$. Two uses of $\mu$ will distinguish
the fixed and moving points of $D$.

\section{Fixed points and arithmetic}\label{sec:fixed}

The prefix of length zero gives an $M$-set injection
\[
                       \eta:V\longrightarrow D,\qquad
                       \eta(v)=\mu(v,q_{0,0_G}).
\]
Every point in its range is fixed by $G$. Hence for each $M$-set
$A$ there is a set $A^*$ of $N$ with $E(A^*)=\eta[A]$. For
$L\subseteq A$ in $M$ this convention gives $L^*\subseteq A^*$
in $N$. In fact it gives every subset of $A^*$ in $N$. This
observation can be repeated one level at a time.

\begin{lemma}\label{lem:fixed}
For every $M$-set $A$ there are external bijections
\[
        f_j:\Pow_M^j(A)\longrightarrow E\bigl(\Pow_N^j(A^*)\bigr),
        \qquad j=0,1,2,\ldots ,
\]
where $\Pow^0$ is the identity and $j$ ranges over standard natural
numbers. Each $f_j$ is an $M$-set map with pointwise fixed range,
$f_0=\eta|_A$, and
\begin{equation}\label{eq:lift}
          x\in_M B\quad\Longleftrightarrow\quad
          f_j(x)\in_N f_{j+1}(B)
\end{equation}
for $x\in\Pow_M^j(A)$ and $B\in\Pow_M^{j+1}(A)$.
If $A$ is strongly Cantorian in $M$, then $A^*$ is strongly
Cantorian in $N$.
\end{lemma}
\begin{proof}
Assume $f_j$ has been constructed. For an $M$-subset $B$ of its
domain, put
\[
                         f_{j+1}(B)=E^{-1}(f_j[B]).
\]
Every point of $f_j[B]$ is fixed, so the set is supported. Its code
is fixed as well by \eqref{eq:twist} and injectivity of $E$.
The operation has an $M$-set graph, since direct image under the
parameter $f_j$ and application of $E^{-1}$ both preserve type.
It is injective and gives \eqref{eq:lift}. For surjectivity take
any $N$-subset $b$ of $\Pow_N^j(A^*)$. Then $f_j^{-1}[E(b)]$
is an $M$-subset of $\Pow_M^j(A)$ and maps to $b$. This completes
the induction. The last assertion follows from
Proposition~\ref{prop:criterion} applied to $\eta[A]$.
\end{proof}

\Needspace{7\baselineskip}
\begin{proposition}\label{lem:omega}
The model $N$ satisfies $\Ax$. The isomorphism of arithmetic and
of the successive power sets asserted in Theorem~\ref{thm:main}
exists for every choice of $I$ and $\pi$ above.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{lem:fixed} to $A=\omega^M$ and write $W=A^*$.
The order transported by $\eta$ to the members of $W$ is a set in
$N$ by Lemma~\ref{lem:transfer}. Every nonempty $N$-subset of $W$
pulls back to a nonempty $M$-subset of $\omega^M$, so it has a least
point for this order. This proves the well-order assertion inside
$N$, even if the order is externally ill-founded. It has no last
point, and every nonfirst point has an immediate predecessor.

Inside $N$, compare this order with $\omega^N$ by matching elements
whose strict predecessor segments are isomorphic. The relation is
stratified, with all points at one type and all isomorphisms one
type higher. An isomorphism of well-orders is unique, by the least
point of disagreement, and no well-order is isomorphic to a proper
initial segment of itself, by the least moved point. Thus each point has at most one
match. Restricting a witnessing isomorphism to a smaller predecessor
segment again gives a match, so the matching relation is a set
isomorphism of initial segments. If both were proper, its own graph
would witness a match of the least omitted points. Neither whole order can match a
proper initial segment of the other, since every nonempty proper
initial segment has a last point. We have obtained an $N$-set
isomorphism $p:W\to\omega^N$. As $W$ is strongly Cantorian,
so is $\omega^N$, which proves Counting.

It remains to check the operations. An external order isomorphism
alone need not settle this for nonstandard orders. Code a triple
$(x,y,z)$ by the Kuratowski pair of the Kuratowski pairs $(x,y)$ and
$(z,z)$. For elements of $A$ this code lies in $\Pow_M^4(A)$, so a
ternary relation lies in $\Pow_M^5(A)$. Conversion from homogeneous
triples to these codes is stratified in $M$, with all three entries
at the same type. By \eqref{eq:lift}, $f_5$
carries each such relation to the same relation on the corresponding
members of $W$, with the pairs now formed in $N$. In particular the
graphs of addition and multiplication transported from $M$ exist
in $N$. One may decode the triples into homogeneous tuples there by
a stratified comprehension, since the three entries occur at equal
depth.

After transport by $p$, these operations on $\omega^N$ satisfy the
recursion equations for addition and multiplication, since zero and
successor are preserved by order isomorphisms. Induction in $N$ on
the second argument gives uniqueness, first for addition and then
for multiplication. Thus $p\circ f_0$ preserves arithmetic. Taking
successive direct images of $p$ inside $N$ and composing the resulting
bijections with the $f_j$ gives the asserted isomorphism at every
level.
\end{proof}

The power sets in this argument are computed inside the two models.
The index $j$ in Lemma~\ref{lem:fixed} is external.

\section{Countable families of pairs}\label{sec:pairs}

We now use the second kind of tag in \eqref{eq:action}. Fix
$v_*\in V$ in $M$, and put
\[
 a_{m,k,b}=\mu(v_*,r_{m,k,b}),\qquad
 A_{m,k}=E^{-1}(\{a_{m,k,0},a_{m,k,1}\}).
\]
The points $a_{m,k,b}$ are distinct for distinct triples. In $N$ the
set $A_{m,k}$ is the pair formed by the two points at position $m$ in
row $k$. Since its extension is invariant under all of $G$, the pair
is fixed. In contrast, the two points and their singletons transform
as follows.
\begin{align}
          g a_{m,k,b}&=a_{m,k,b+g(m,k)},&
          g A_{m,k}&=A_{m,k},\label{eq:flips}\\
          g\sigma(a_{m,k,b})&=\sigma(a_{m,k,b+g(m,\pi k)}).
          \label{eq:singleflips}
\end{align}
The last identity follows from \eqref{eq:sigma}. The change from $k$
to $\pi k$ is the entire difference between the two actions.

For $L\subseteq I$ in $M$ define the family $X_L$ in $N$ and its
union $U_L$ by
\begin{equation}\label{eq:rows}
 \begin{aligned}
  E(X_L)&=\{A_{m,k}:m\in\omega^M,\ k\in L\},\\
  E(U_L)&=\{a_{m,k,b}:m\in\omega^M,\ k\in L,\ b\in\two\}.
 \end{aligned}
\end{equation}
Both extensions are invariant $M$-sets, and \eqref{eq:E} gives
$U_L=\bigcup_N X_L$. The assignment of points to triples has a
homogeneous graph in $M$. Forming the pair $A_{m,k}$ raises type
by one, which can be compensated by \eqref{eq:link} on the strongly
Cantorian domain $\omega^M\times L$. Hence both extensions are
strongly Cantorian in $M$. Since all members of $E(X_L)$ are fixed,
Proposition~\ref{prop:criterion} gives $\SC(X_L)$ in $N$.

\begin{proposition}\label{thm:rows}
If $\omega^M\times L$ is countably infinite in $M$, then $X_L$ is
countably infinite in $N$. For every nonempty $L$ the map $U_L\to X_L$
taking each point to its pair is a two-to-one surjection in $N$ with
no section. A single row $Y_k=U_{\{k\}}$ has no countably infinite
subset in $N$.
\end{proposition}
\begin{proof}
An $M$-bijection $\omega^M\to\omega^M\times L$ gives a bijection
$\eta(m)\mapsto A_{r,k}$ when $m$ is sent to $(r,k)$. This graph
has fixed endpoints, so it gives an $N$-bijection from $W$ to $X_L$
by Lemma~\ref{lem:transfer}. Apply Proposition~\ref{lem:omega}.

The incidence map $a_{m,k,b}\mapsto A_{m,k}$ has an $M$-set graph
by the index calculations above. Equation~\eqref{eq:flips} makes it
equivariant, so it exists in $N$. Write $\delta_{m,k}$ for the flip
nonzero only at $(m,k)$. If a section had support $n$, then for any
$k\in L$ its value at $A_{n,k}$ would have to be fixed by
$\delta_{n,k}\in K_n$. This flip interchanges the two possible values.

Finally, the image of an injection $W\to Y_k$ with support $n$ would
consist of points fixed by $K_n$. In row $k$ these are exactly the
points at positions $m<n$. In $M$ we have $|[0,n)|=\TP^2(n)$ by
induction. Both sides lie two types above $n$ and start at zero.
The left side increases by one on adjoining $n$, and the right
side does so because $\TP$ commutes with successor.
By Counting this cardinal is $n$. Composing the transferred graph
with $\eta|_{\omega^M}$ would therefore give an $M$-injection of
$\omega^M$ into a set equipollent with $[0,n)\times\two$. This is
impossible even for nonstandard $n$.
\end{proof}

\Needspace{13\baselineskip}
\begin{theorem}[Comparison of unions of rows]\label{thm:boolean}
Let $L,R$ be $M$-subsets of $I$. The maps below are in $N$, and
the conditions on labels are evaluated in $M$.
\begin{align}
  \text{There is an injection }U_L\into U_R
           &\quad\Longleftrightarrow\quad L\subseteq R,\label{eq:le}\\
  \text{There is a surjection }U_L\onto U_R
           &\quad\Longleftrightarrow\quad R\subseteq L
                    \quad(R\ne\varnothing),\label{eq:onto}\\
  \T U_L &\quad\cong\quad U_{\pi[L]},\label{eq:T}\\
  U_L\text{ is Cantorian}
           &\quad\Longleftrightarrow\quad\pi[L]=L,\label{eq:cant}\\
  \SC(U_L)&\quad\Longleftrightarrow\quad L\subseteq\Fix(\pi).
                  \label{eq:sc}
\end{align}
A surjection onto $U_\varnothing$ exists only for $L=\varnothing$.
\end{theorem}
\begin{proof}
An inclusion gives the injection in \eqref{eq:le}. In \eqref{eq:onto},
a nonempty $U_R\subseteq U_L$ is a retract of $U_L$ by sending
everything outside $U_R$ to one chosen point of $U_R$.

For necessity take a support $n$ for the proposed graph. If
$k\in L\sm R$, the flip $\delta_{n,k}$ fixes every possible value
and interchanges two arguments. Equivariance forces their images to
coincide. If $k\in R\sm L$, the same flip fixes every argument.
Every value must then be fixed, so the two interchanged points in
the target are missed. This proves both comparisons.

For \eqref{eq:T} move the row label with the flip, using the bijection
\begin{equation}\label{eq:bijection}
              \sigma(a_{m,k,b})\longmapsto a_{m,\pi k,b}.
\end{equation}
Both sides are injective functions of $(m,k,b)$ with $M$-set graphs
by type adjustment on $\omega^M\times L\times\two$. Compose the
inverse of the first with the second. Equations~\eqref{eq:flips}
and~\eqref{eq:singleflips} make the result equivariant, so
Lemma~\ref{lem:transfer} gives the bijection in $N$. By \eqref{eq:le}
two row unions are equipollent precisely when their sets of labels
coincide. This proves \eqref{eq:cant}.

For the singleton map itself the label must stay in place. If $\pi$
fixes $L$ pointwise, $g$ and $\tau(g)$ act identically on $E(U_L)$.
If $\pi k\ne k$ for some $k\in L$, then for every $n$ the flip
$g=\delta_{n,k}$ moves $a_{n,k,0}$ and $\tau(g)$ fixes it.
Proposition~\ref{prop:criterion} gives \eqref{eq:sc}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Take $I=\{0,1,2\}$ with $\pi$ interchanging $0$ and $1$.
Theorems~\ref{thm:comp} and~\ref{thm:equiv} and
Proposition~\ref{lem:omega} give the model and the isomorphisms.
In this model $X_{\{0\}}$ is a countably infinite strongly Cantorian
family of disjoint pairs. Its union $Y_0$ has $\T Y_0\cong Y_1$.
Since $\{0\}$ and $\{1\}$ are incomparable under inclusion,
\eqref{eq:le} and \eqref{eq:onto} exclude all four maps in
\eqref{eq:bad}.
\end{proof}

\begin{corollary}\label{cor:subfamilies}
If $\pi k\ne k$, a subfamily of $X_{\{k\}}$ has strongly Cantorian
union exactly when it is finite in $N$. For every subfamily infinite
in $N$ all four comparisons in \eqref{eq:bad} fail for its union.
\end{corollary}
\begin{proof}
Every subfamily is strongly Cantorian, so Proposition~\ref{prop:finite}
settles the finite case. Enumerate the row in $N$ by
$p(\eta(m))\mapsto A_{m,k}$ as in Proposition~\ref{thm:rows}.
An infinite subfamily has unbounded indices in $\omega^N$ since
every bounded subset is internally finite. Given a proposed support
$n\in\omega^M$, take the bound $p(\eta(n))$ in $\omega^N$.
Some pair $A_{m,k}$ in the subfamily has index at least this large.
Since $p\circ\eta$ preserves order, $m\ge n$.
The flip $\delta_{m,k}$ moves its two points and fixes
every singleton of a point of the union. The flip $\delta_{m,\pi k}$
does the reverse. Both lie in $K_n$, so the argument of
Theorem~\ref{thm:boolean} excludes all four maps.
\end{proof}

The composite $Y_0\to X_{\{0\}}\to\{\ast\}$ now exhibits the
failure of composition for small maps. Each fibre of the first map
has two elements, and the sole fibre of the second is countably
infinite and strongly Cantorian.

In this model three countably infinite families without choice
functions give three distinct outcomes.
\[
\begin{array}{c@{\qquad}l}
 L & \text{Property of } U_L\\ \hline
 \{2\} & \text{strongly Cantorian}\\
 \{0,1\} & \text{Cantorian but not strongly Cantorian}\\
 \{0\} & \text{incomparable with }\T U_L\text{ by injections or surjections}
\end{array}
\]
For the middle family \eqref{eq:bijection} exchanges the two rows.
For the last family, even though the singleton graph fails to exist,
$x\mapsto\{\{x\}\}$ has a set graph. More generally, for each fixed
standard integer $r\ge1$, the map $x\mapsto\sigma^r(x)$ on $U_L$
has an $N$-set graph exactly when $L\subseteq\Fix(\pi^r)$. Indeed the graph
exists in $M$ by type adjustment on $E(U_L)$, and
$g\sigma^r(x)=\sigma^r(\tau^r(g)x)$ by \eqref{eq:sigma}. The same
flip test applies with $\pi^r$ in place of $\pi$.

\paragraph{The role of the permutation.}\label{rem:RB}
Forster \cite[Remark~1]{Forster} and Forster, Lewicki and Vidrine
\cite[Lemma~33]{FLV} discuss the invariance of $\SCU$ under internal
Rieger--Bernays permutations. Although $h$ is an $M$-set permutation,
it is not internal to the model with extension map $e$ whenever $\pi$
moves a row. In that model Lemma~\ref{lem:transfer} applies with the
identity automorphism. For any $n$ and moved $k$, the flip at $(n,k)$
moves $a_{n,k,0}$ and fixes $h(a_{n,k,0})$, which lies in row
$\pi^{-1}k$. Hence no $K_n$ supports the graph of $h$.

\Needspace{16\baselineskip}
\section{The action on cardinals}\label{sec:cardinals}

So far the labels in \eqref{eq:rows} have been parameters in $M$.
To exhibit sequences of cardinals in $N$, we need the assignment of
a cardinal to a set of labels to be a single map in $N$. The fixed
copy $I^*$ of Section~\ref{sec:fixed} provides its domain.

\begin{proposition}\label{prop:embedding}
In $N$ the set $I^*$ is strongly Cantorian and
$\pi^*:\eta(k)\mapsto\eta(\pi k)$ is a set permutation of $I^*$.
There is an order embedding
\[
        c:(\Pow_N(I^*),\subseteq)\longrightarrow
                          (\card^N,\le),\qquad c(L^*)=|U_L|^N,
\]
where the order on cardinals is by injection. It satisfies
\begin{equation}\label{eq:intertwine}
                \TP(c(B))=c(\pi^*[B])\qquad(B\subseteq I^*).
\end{equation}
\end{proposition}
\begin{proof}
Lemma~\ref{lem:fixed} gives strong Cantorianity and identifies every
$N$-subset of $I^*$ with a unique $L^*$. Transfer on fixed points
gives the graph of $\pi^*$. In $M$ the assignments $L\mapsto L^*$
and $L\mapsto U_L$ have set graphs. Indeed in the definitions of
their extensions put $L,L^*,U_L$ at type one and $m,k,b,\eta(k)$
and $a_{m,k,b}$ at type zero. Both $L^*$ and $U_L$ are fixed
points of $D$, because their extensions are invariant. Thus
$F:L^*\mapsto U_L$ is a set map in $N$ by Lemma~\ref{lem:transfer}.

Work now in $N$. The domain $P=\Pow_N(I^*)$ is strongly Cantorian.
To take cardinals of the values of $F$, use the edge test
\[
  \pr{z}{\kappa}\in c
  \quad\Longleftrightarrow\quad
  \exists x\in P\,
       \bigl(\pr{z}{\{x\}}\in S_P\land \kappa=|F(x)|\bigr).
\]
Here $x$ and $F(x)$ have type zero, while $z$ and $\kappa$ have
type one. This gives a set graph. Equations~\eqref{eq:le} and
\eqref{eq:T} prove order reflection, order preservation and
\eqref{eq:intertwine}, since $(\pi[L])^*=\pi^*[L^*]$.
\end{proof}

In particular, the restriction of $\TP$ to the range of $c$ has a
set graph, obtained by conjugating the direct image action of $\pi^*$
by $c$. No global graph for $\TP$ is needed.

\begin{corollary}\label{cor:orbits}
From any $M\models\NF+\Ax$ one obtains a single $N\models\NF+\Ax+\Bad$
with three sequences satisfying $\kappa_{n+1}=\TP(\kappa_n)$. The first
has pairwise incomparable terms, the second increases strictly and
the third decreases strictly. Each term is the cardinal of
a union of a countably infinite family of disjoint pairs.
\end{corollary}
\begin{proof}
In $M$ take $I=\mathbb Z^M$, coded by signed natural numbers, and
$\pi k=k+1$. This $I$ is strongly Cantorian. A single row gives
$\Bad$ by Theorem~\ref{thm:boolean}. For $n\in\omega^M$, viewed as
a nonnegative integer, take $H_n$ in turn to be
\[
            \{n\},\qquad \{j\in I:j\le n\},\qquad
                          \{j\in I:n\le j\}.
\]
In each case $\pi[H_n]=H_{n+1}$. The first sets are pairwise
incomparable under inclusion, the second increase strictly and the
third decrease strictly. Each $\omega^M\times H_n$ is countably
infinite in $M$, using $r\mapsto n-r$ or $r\mapsto n+r$ for the
half-lines and the diagonal enumeration of $\omega^M\times\omega^M$.
Proposition~\ref{thm:rows} gives countability of the families in $N$.

To see that these are internal sequences, the map
$\eta(n)\mapsto H_n^*$ has an $M$-set graph by type adjustment on
$\omega^M$. Both endpoints are fixed, so the graph transfers to $N$.
Precompose with $p^{-1}:\omega^N\to W$ from
Proposition~\ref{lem:omega} and postcompose with $c$.
Equation~\eqref{eq:intertwine} gives the recursion throughout
$\omega^N$.
\end{proof}

\section{Consistency and conservation}\label{sec:conclusions}

\begin{proof}[Proof of Theorem~\ref{thm:strength}]
Proposition~\ref{prop:finite} gives $\NF\vdash\neg\SCU\Rightarrow\Ax$.
Every two-element set has a singleton graph, obtained by adjoining
its two edges. Thus $\NF\vdash\Bad\Rightarrow\neg\SCU$, since a
singleton graph on the union would give the first injection in
\eqref{eq:bad}. Together with Theorem~\ref{thm:main}, these two
implications prove the second equiconsistency by completeness.

For the positive side, assume $\Con(\NF)$. Orey's theorem
\cite{Orey}, in the form explained by Holmes \cite[p.~33]{Holmes},
gives
\[
                         \NF+\Ax\ \vdash\ \Con(\NF).
\]
The consistency sentence uses the arithmetic of the Frege natural
numbers. The theory $\NF$ is recursively axiomatized and supports
the arithmetic required for the second incompleteness theorem.
In particular, the graphs of arithmetic operations allow arithmetic
formulas to be stratified with all number variables at one type.
If $\NF$ proved $\Ax$, it would prove its own consistency.
Consequently $\NF+\neg\Ax$ is consistent, and every model of this
theory satisfies $\SCU$ by Proposition~\ref{prop:finite}. The
reverse implication follows by inclusion of theories.

Finally, in $\ZFC$ the construction of Holmes and Wilshaw
\cite[Theorem~2.3 and \S\S5.3--5.4]{HW} supplies an $\omega$-model
of $\NF$. Appendix~\ref{app:omega} details the passage to standard
natural numbers. Every standard finite cardinal is fixed by $\TP$,
so this model satisfies $\Ax$. It supplies the input to
Theorem~\ref{thm:main} and also establishes the consistency needed
on the positive side.
\end{proof}

The model obtained from $\NF+\neg\Ax$ has no infinite strongly
Cantorian set. It answers a question considered by Forster
\cite[p.~1]{Forster}. Over consistent $\NF$, the principle $\SCU$
does not imply Counting. This proof leaves the consistency of
$\NF+\Ax+\SCU$ undetermined.

For a model $M$ of $\NF$ and a standard integer $r\ge0$, let $\Ar_r(M)$ have sorts
$\Pow_M^j(\omega^M)$ for $0\le j\le r$, with membership between
successive sorts and $0,1,<,+,\cdot$ on the bottom sort. Write
$\Ar_{<\omega}(M)$ for the structure with all these standard levels.
Equality is within a sort, even when two sorts overlap in $M$.
Each sentence uses only finitely many sorts and is interpreted by
restricting each quantifier to the indicated set of the model.

\begin{corollary}\label{cor:conservative}
The models of $\NF+\Ax$, $\NF+\neg\SCU$ and $\NF+\Ax+\Bad$ yield
the same structures $\Ar_{<\omega}$ up to external isomorphism.
Consequently the three theories remain equiconsistent on adjoining
any common set of sentences in this language. They have the same
consequences in the language of each $\Ar_r$, in particular in
first-order arithmetic.
\end{corollary}
\begin{proof}
The third theory implies the second and the second implies the first.
Conversely, given a model $M$ of the first, take $N$ as in
Theorem~\ref{thm:main}. The maps in Proposition~\ref{lem:omega}
use the same $p$ and the same recursively defined $f_j$ at every
depth. Thus their restrictions agree on common sorts. Together
they give an isomorphism $\Ar_{<\omega}(M)\cong\Ar_{<\omega}(N)$,
so all the added sentences hold in $N$ if they hold in $M$.
Completeness gives equiconsistency. Taking a single negated
sentence gives the assertion about consequences.
\end{proof}

Return to $X=X_{\{0\}}$ in the proof of Theorem~\ref{thm:main}.
The enumeration of $X$ identifies each infinite subfamily $Z$ with
an infinite subset $B$ of $\omega^N$. In $N$ the rank map
$b\mapsto |B\cap[0,b)|$ on $B$ has a set graph by two applications
of \eqref{eq:link}. It starts at zero and increases by one at each
successive member of $B$. Since $B$ has no last member, its ranks
form an inductive set. The inverse map thus enumerates $B$ in
increasing order. Yet by Corollary~\ref{cor:subfamilies}, for every
such $Z$ the individual graphs $S_A$, $A\in Z$, cannot
be collected into a set. Their union would be the forbidden graph
$S_{\bigcup Z}$. The obstruction persists on every infinite
subfamily even though the construction preserves all the structures
$\Ar_r$.

\Needspace{12\baselineskip}
\appendix
\section{A ground model with standard natural numbers}\label{app:omega}

We give the countable case of the type selection argument of
Holmes and Wilshaw \cite[\S2.3.1]{HW}. The point of the selection is
to preserve the value of every closed term denoting a natural number.
Consistency of $\NF$ alone would not ensure that the starting model
satisfies Counting.

\paragraph{The typed input.}
In $\ZFC$ put $\mathfrak c=2^{\aleph_0}$ and choose the parameters
of \cite[Definition~3.3]{HW} as follows.
\[
          \kappa=\aleph_1,\qquad \lambda=\beth_{\mathfrak c^+},
                      \qquad \mu=\beth_{\lambda^+}.
\]
Here $\lambda$ is a strong limit of cofinality $\mathfrak c^+$,
and $\mu$ is a strong limit of cofinality $\lambda^+$. The construction
of \cite[\S\S3--4, especially Corollary~3.33]{HW} gives a tangled
type structure with infinite sorts indexed by $\lambda$. We use two
of its properties. On any finite increasing list of indices, reading
membership between consecutive selected sorts gives the corresponding
fragment of simple type theory. Also, for $\beta<\alpha<\lambda$,
every external countable subset of sort $\beta$ occurs as the
$\beta$-extension of an object of sort $\alpha$.

In such a list consider the Frege natural numbers at position $i$.
The elements counted have sort $i-2$, sets of these elements have
sort $i-1$, Kuratowski pairs of the elements have sort $i$, and
bijections have sort $i+1$. Inductive sets of cardinals also have
sort $i+1$. Thus positions $i-2$ through $i+1$ suffice, including
for the definitions of all standard numerals, since successor is
homogeneous. There are arbitrarily long finite lists of
distinct points of sort $i-2$. Typed comprehension represents the finite subsets
and finite graphs on these points, so every standard numeral exists
and distinct numerals have distinct values. The external collection
of these numerals is countable,
so it is represented at position $i+1$. It is inductive and contains
the least inductive set. External induction gives the reverse
inclusion. In particular the naturals in this finite interpretation
are standard.

\paragraph{Coherent theories of finite intervals.}
Use the language of simple type theory with sorts indexed by
$\mathbb Z$. Add a constant in each sort and a Skolem function for
each existential formula of the original language. Include all
translates of these symbols under shifts of the sorts, with their
defining formulas shifted accordingly. We add no comprehension instances
for formulas containing the new symbols. Fix an external well-order of each sort of the
tangled structure. On a finite list interpret each Skolem function
by the least witness in the designated sort, with the least element
as default. Use the least elements for the constants too. Count all
sorts in a symbol's defining formula as part of the interval it uses.
With this convention, interpretations agree on contiguous subintervals.

For $r\ge1$ colour the $r$-element subsets of $\lambda$ by the complete
theories of their increasing lists in this expanded language, after
renaming the positions $0,\ldots,r-1$. There are at most $\mathfrak c$
colours. For every infinite $\nu<\lambda$ take
$\theta=\max(\nu,\mathfrak c)$. The finite-exponent Erd\H{o}s--Rado
theorem \cite{ER} gives
\[
                \beth_{r-1}(\theta)^+
                         \longrightarrow(\theta^+)^r_\theta ,
\]
where $\beth_0(\theta)=\theta$ and each step takes a power-set
cardinal. The left side is below $\lambda$. Thus sufficiently large
subsets of $\lambda$ contain homogeneous sets of size at least $\nu$.

\Needspace{9\baselineskip}
Choose a colour $c_1$ with homogeneous sets of unbounded size below
$\lambda$. This is possible since $\cf(\lambda)>\mathfrak c$.
Given $c_r$ with this property, apply the partition relation for
$r+1$ inside arbitrarily large $c_r$-homogeneous sets. The same
cofinality bound yields a colour $c_{r+1}$ occurring this way at
unbounded sizes. Restriction to either consecutive block of $r$
positions gives $c_r$. Translating these theories to every integer
interval therefore gives a consistent assignment of truth values
to all sentences, invariant under shifts. Indeed, each finite list
of sentences fits in a single interval whose theory is realized.

\paragraph{The term structure.}
In each sort take the closed terms modulo the equalities in these
theories, and define membership by their closed atomic sentences.
Realizability on finite intervals makes these definitions independent
of representatives. For an original-language formula with closed
terms substituted, induction on the formula identifies truth in the
term structure with the assigned truth value. In the existential
step the corresponding Skolem term supplies a witness, and the
converse follows by existential introduction in a common interval.
This proves typed extensionality and comprehension. Translation of
terms by one sort induces a bijection $s$ from each sort to the next
preserving membership, with inverse given by the opposite translation.

If a closed term $t$ denotes a natural number at sort $i$, take an
interval containing the term, all sorts in its symbol definitions,
and positions $i-2$ through $i+1$. Its complete theory occurs on an
actual list of sorts in the tangled structure. There $t$ equals a
particular standard numeral. The sentence expressing this equality
fits in the same interval, however long the numeral, and so holds in
the term structure. This is where retaining the complete theory of
each interval preserves standardness.

\Needspace{15\baselineskip}
\paragraph{The collapse.}
On sort zero define $x\in^* y$ by $x\in_0 s(y)$, where $\in_i$
denotes membership from sort $i$ to sort $i+1$. For every integer $i$,
\[
        x\in^* y\quad\Longleftrightarrow\quad
                         s^i(x)\in_i s^{i+1}(y).
\]
Consequently a stratified formula translates to a typed formula by
sending each value at level $i$ to its image under $s^i$. Each
quantifier still ranges over the whole designated sort. For a
variable collected at level zero, typed comprehension gives an
object of sort one, and $s^{-1}$ brings it back to sort zero.
Extensionality follows from extensionality at sort one. This gives
$\NF$. The same translation applied to the Frege definition of the
naturals and to each numeral shows that all natural numbers in the
collapse are standard. Hence $\TP$ fixes them all, and \eqref{eq:count}
gives the singleton graph on $\omega$.

\Needspace{24\baselineskip}
\printbibliography
\end{document}